\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=27mm,right=27mm,top=24mm,bottom=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Counting independent sets in pseudorandom graphs and multicolour Ramsey numbers},
 pdfauthor={Bernardo Quintero},
 pdfsubject={Sparse graphs, independent sets and Ramsey numbers},
 pdfkeywords={Ramsey theory, pseudorandom graphs, even cycles, bicliques}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\FF}{\mathbb F}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\ex}{\operatorname{ex}}
\newcommand{\bfone}{\mathbf1}

\title{\bfseries Counting independent sets in pseudorandom graphs and multicolour Ramsey numbers}
\author{Bernardo Quintero\\[-1pt]\small\href{mailto:bernardo.quintero@gmail.com}{bernardo.quintero@gmail.com}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For fixed $s\ge2$ and $t>(s-1)!$ we prove
$r(K_{s,t},K_{s,t},K_n)=\Theta_{s,t}((n/\log n)^s)$.
This includes $r(C_4,C_4,K_n)$. We obtain the corresponding sharp orders
for two copies of $C_6$ or $C_{10}$ against a clique and allow the number
of forbidden colours to grow polynomially. For a single cycle we obtain
$r(C_{2j},K_n)\gg n(n/\log n)^{1/(2j-2)}$ for $j=2,3,5$.
The main ingredient is a bound on independent sets of size $C(M/d)\log M$
under a degree variance bound and a restriction on common neighbourhoods.
We adapt Shangguan's sampling argument using counts in batches of fixed size.
We also give a negative answer to Verstra\"ete's spectral counting question
in two formulations. Our examples allow $(d/M)\log M$ to
diverge arbitrarily slowly. The case of polynomially small density remains
open. Keeping the scale $\lambda/\log M$ in the counting bound, the
worst-case multiplier of $M/(d+1)$ over all densities has order
$\log^2 M/\log\log M$. At each limiting density $1-1/s$ with $s$ a prime power,
we determine the leading constant of the threshold.
\end{abstract}

\section{Ramsey numbers with two forbidden colours}
Write $r_k(H;K_n)$ for the least order of a complete graph in which every $(k+1)$-colouring of the edges gives a copy of $H$ in one of the first $k$ colours or a clique of order $n$ in the last. We call the first $k$ colours the forbidden colours. Thus $r_1(H;K_n)=r(H,K_n)$. All graphs are simple unless we temporarily include loops in matrix calculations. All logarithms are natural.

\begin{theorem}\label{main}
For fixed $s\ge2$ and $t>(s-1)!$, as $n\to\infty$,
\[
                r_2(K_{s,t};K_n)=\Theta_{s,t}((n/\log n)^s).
\]
For $j=2,3,5$ we have
\[
                r_2(C_{2j};K_n)=\Theta((n/\log n)^{j/(j-1)}).
\]
\end{theorem}

Alon and R\"odl \cite[Lemma~3.3 and Theorems 3.4, 3.7--3.9]{AR} obtained the upper bounds and the matching orders with three or more fixed forbidden colours. For two forbidden colours a logarithmic gap remained \cite[Table~1]{LM}. Chen, Liu, Yang and Ye \cite[\S9]{CLYY} ask for the first conclusion for sufficiently large fixed $t$. The case $s=t=2$ is also the first cycle case. We include a version with growing $k,t$ below. Yang~\cite[Question~1.2]{Yang} asks a related question about two forbidden colours for powers of rooted graphs. The bicliques here arise from a star rooted at all its leaves.

\begin{theorem}\label{single}
For $j=2,3,5$, as $n\to\infty$,
\[
       r(C_{2j},K_n)\gg n(n/\log n)^{1/(2j-2)} .
\]
Also $r(K_{3,3},K_n)\gg n^2/\log n$.
\end{theorem}

The three cycle bounds halve the logarithmic exponents in the denominators
of the lower bounds in \cite[pp.~155--156]{MV}. In particular we get
$\Omega(n^{3/2}/\sqrt{\log n})$ for $C_4$, compared with
$\Omega(n^{3/2}/\log n)$ from Bohman and Keevash~\cite[Theorem~1.3]{BK}.
Verstra\"ete~\cite[p.~74]{V} pointed out cycle applications of a stronger
counting estimate. For comparison, the bound $\Omega(n^2/\log^2 n)$ for
$K_{3,3}$ can be deduced by applying \cite[Theorem~1]{MV} to the norm
graphs of \cite{ARS,Szabo} over fields of order $q=2^a$.
Section~\ref{norm} with $s=t=3$ and $h=1$ gives the exclusion of
$K_{3,3}$ and the spectral bound $q$. Here $X+X=0$ rules out loops. The ordinary cycle versus clique
problems remain open.

\begin{theorem}\label{grow}
Fix $s\ge2$ and $B_0>0$. For all sufficiently large $n$,
uniformly for $2\le k\le n^{B_0}$ and $(s-1)!<t\le n^{B_0}$,
\[
           r_k(K_{s,t};K_n)=\Theta_{s,B_0}\big(t(kn/\log n)^s\big).
\]
For $j=2,3,5$ and the same range of $k$,
\[
           r_k(C_{2j};K_n)=\Theta_{B_0}((kn/\log n)^{j/(j-1)}).
\]
\end{theorem}

For $K_{2,t}$ and fixed $k=2$, Proposition~3 of Lenz and Mubayi \cite{LM} already gives the matching order for $\log_2 n\le t\le n^{B_0}$. Their Theorem~4(i) covers $n\ge128\log^2 t$ with denominator $\log^4(nt)$ for two forbidden colours. Here the sharp order includes $t=o(\log n)$, even $t=2$, and the dependence on growing $k$ is uniform. The lower bounds use several graph constructions from the literature, with a new analysis of their independent sets. All the fixed-parameter lower bounds will follow from one counting result.

\subsection{Independent sets at the single-logarithm scale}\label{singlelog}
Let $i_m(G)$ count independent subsets of size $m$. For a graph on $M$ vertices, write $N(x)$ for the set of neighbours of $x$ and $d_U(x)=|N(x)\cap U|$. We work with a density parameter $1/Q$, where $Q$ is real and tends to infinity. The following statement allows the expected degree $d=M/Q$ to differ from the actual degrees.

\begin{theorem}\label{count}
Fix $B>1$, $\eta,C>0$ and an integer $a\ge2$. Let $G$ be a graph
on $M$ vertices. Suppose
\[
             M\le Q^B,\qquad d=M/Q,\qquad
             \max\{\sqrt d,Q^\eta\}\le D\le d.
\]
Suppose also that for every vertex set $U$,
\begin{equation}\label{variance}
    \sum_y (d_U(y)-|U|/Q)^2\le C D^2 |U|,
\end{equation}
and that any $a$ distinct vertices have at most $D Q^{-\eta}$ common neighbours. Put $R=QD$. There exist constants $A,C_0$ depending only on $B,\eta,C,a$ such that for $Q$ sufficiently large in terms of the same parameters and every integer $m\ge A Q\log Q$,
\begin{equation}\label{bound}
                 i_m(G)\le (C_0 R/m)^m .
\end{equation}
\end{theorem}

Taking $U=V(G)$ in \eqref{variance} gives $|\bar d-d|\le\sqrt C D$ for the actual average degree $\bar d$. For instance a graph with adjacency matrix $A_G$ satisfying $\|A_G-J/Q\|_{2\to2}\ll\sqrt d$ satisfies \eqref{variance} with $D=\sqrt d$, where $J$ is the all-ones matrix. If $d$ grows as a fixed positive power of $Q$, a polylogarithmic common-neighbour bound for any fixed tuple length suffices in this case.

The proof follows Shangguan~\cite[Sections~4--6]{Shangguan}, who counted
independent sets in a particular random $K_4$-free graph to determine
the order of $r(4,n)$. Chen~\cite{Chen} also obtained that order.
As Shangguan explains, the centring of the sampling tests comes from
\cite[\S4]{Fixed} and the successive restriction of the index set from
\cite{Davis}, in particular the pilot sample and successive masks.
The deletion algorithm is a variant of the Kleitman--Winston
method~\cite{KW}. See also Samotij~\cite{Sam}.

Here we use signed counts of neighbourhood hits in batches of fixed size.
Their means do not depend on the batch size. We derive the required
overlap moments from a bound on common neighbours of tuples. This lets
us construct a small family of sets covering most of any sparse remainder.
Counting sample sequences in these covers then bounds the number of
records produced by the deletion algorithm.

\paragraph{Monotonicity in the set size.}
For integers $m\ge1$, $(m!i_m(G))^{1/m}$ is nonincreasing in $m$.
If $i_m>0$, a uniform ordered independent $m$-tuple of distinct
vertices has entropy $\log(m!i_m)$. Its successive conditional entropies
are nonincreasing by exchangeability and conditioning. The entropy of the
first $l$ entries, $1\le l<m$, is thus at least $(l/m)\log(m!i_m)$
and at most $\log(l!i_l)$. Vanishing counts cause no difficulty.
Since $(m!)^{1/m}$ is nondecreasing, $i_m^{1/m}$ is nonincreasing too.
\subsection{A question of Verstra\"ete}
An $(M,d,\lambda)$-graph is $d$-regular and its adjacency matrix on the orthogonal complement of the constant functions has norm at most $\lambda$. Verstra\"ete \cite[Question~16, p.~74]{V} asks if some absolute $C_*$ guarantees
\begin{equation}\label{question}
      i_m(G)\le (4e^2\lambda/\log M)^m,\qquad
      m=\left\lceil C_*\frac{M\log M}{d+1}\right\rceil ,
\end{equation}
whenever $\lambda>(\log M)^2$. We use a ceiling for the size left
unrounded in the question. A floor or nearest integer gives the same
negative answer. In an earlier formulation~\cite[Conjecture~5]{VS},
Verstra\"ete asks for $(C\lambda/\log M)^m$ for all $m\ge CM\log M/d$,
with one constant $C$. Theorem~\ref{negative} refutes this too. Take
$C_*=2C$ and use $d\ge1$. Both families in Theorem~\ref{negative}
attain the stated norm on $\mathbf1^\perp$, as in the exact-norm
convention of~\cite{VS}.

The estimate of Alon and R\"odl uses a squared logarithm in both
places~\cite[Theorem~15]{V}. Verstra\"ete also asks about specific
families. Theorem~\ref{count} gives \eqref{question} for regular graphs
meeting its hypotheses with $Q=M/d$ and $D\asymp\lambda$, provided
$Q$ and $C_*$ are sufficiently large in terms of the fixed parameters
and the comparison constants. Indeed $m\ge(C_*/2)Q\log Q$ and
$R/m\le(1+1/d)D/(C_*\log M)$.
The same calculation applies after removing loops in the polarity and
norm graphs of Section~\ref{applications}, using their looped degree
and spectral bounds as parameters.

\begin{theorem}\label{negative}
There is a sequence of $(M,d,\lambda)$-graphs with $d=o(M)$ and $\lambda=\sqrt d>(\log M)^2$ such that for every fixed $C_*>0$ and $m$ as in \eqref{question},
\[
                      \frac{i_m(G)^{1/m}}{\lambda/\log M}\longrightarrow\infty .
\]
The same failure occurs for a sequence with $d/M\to1/2$ and
$\lambda=\sqrt{d/2}>(\log M)^2$.
\end{theorem}
In both constructions $(d/M)\log M\to\infty$. We give a further example
where this divergence can be arbitrarily slow and $\lambda\le\sqrt{2d}$.
The case $d/M\le M^{-\epsilon}$ for fixed $\epsilon>0$ remains open
under a spectral hypothesis alone.
\begin{theorem}\label{universal}
Write $L=\log M$. For every fixed $c>1/8$, as $M\to\infty$,
uniformly over all $(M,d,\lambda)$-graphs with $\lambda>L^2$,
\[
       i_m(G)^{1/m}=o(\lambda/L),\qquad
       m=\left\lceil c\,\frac M{d+1}\frac{L^2}{\log L}\right\rceil .
\]
For sequences with $d/M\to p_0\in(0,1)$ the same conclusion holds for
$c>p_0/(8\log(1/(1-p_0)))$. If $p_0=1-1/s$ for a prime power $s$,
then for every fixed $0<c\le p_0/(8\log s)$ the ratio to $\lambda/L$
tends to infinity along a sequence in this class.
\end{theorem}

By monotonicity in the set size (Section~\ref{singlelog}), this gives
the order of the worst-case multiplier of $M/(d+1)$ over all densities
at the fixed scale $\lambda/L$. Sufficiency for
$c>2$ already follows from Alon and R\"odl~\cite[Theorem~2.1, (4)]{AR}.
We improve the sufficient constant and give examples establishing necessity.
If the same function of $M$ replaces both logarithms in \eqref{question},
the squared logarithm is necessary in order of magnitude.
Sections~\ref{neg} and~\ref{gaps} prove these claims.
Sections~\ref{signed}--\ref{record} prove Theorem~\ref{count}.
Section~\ref{cover} constructs the covers used for counting.
Sections~\ref{applications}--\ref{many} give the Ramsey applications.
This part can be read independently of Sections~\ref{neg} and~\ref{gaps}.

\paragraph{Formalization and companion files.}
The Lean 4.34.1 project with Mathlib proves Theorems~\ref{count}--\ref{universal},
Proposition~\ref{finite}, Corollary~\ref{profile}, Lemma~\ref{short}
and the $C_4$ cases of Theorems~\ref{main} and~\ref{single}.
The general biclique result beyond $C_4$, the longer cycles, the
$K_{3,3}$ application and Theorem~\ref{grow} rely on the proofs in
Sections~\ref{applications}--\ref{many}. The companion guide
(\texttt{supplement.pdf}) maps the formal statements to their proofs
and identifies the differences from the arguments here.
The package records kernel replay and checks of the exported proofs
of 206 declarations, including auxiliary lemmas, by \texttt{con-ron},
\texttt{con-leche} and \texttt{Nanoda}.

\section{Symplectic graphs}\label{neg}

The obstruction to \eqref{question} is the number of distinct large
independent sets in a familiar graph. Finite-field orthogonality graphs
and counts of totally isotropic subspaces have been used for multicolour
Ramsey lower bounds by Conlon and Ferber~\cite{CF}, Wigderson~\cite{Wig}
and Sawin~\cite[Lemma~8]{Sawin}. Here we use the nonzero vectors to
ensure regularity.

\begin{proof}[Proof of Theorem~\ref{negative}]
Join two nonzero vectors of $\FF_2^{2r}$ when their alternating pairing is one, using
\[
               [(x,y),(x',y')]=x\cdot y'+y\cdot x'
                  \qquad(x,y,x',y'\in\FF_2^r).
\]
Then $M=2^{2r}-1$, $d=2^{2r-1}$, and $A_G^2=2^{2r-2}(I+J)$ since two different nonzero vectors impose two independent equations. Thus the norm on $\mathbf1^\perp$ is $\lambda=2^{r-1}=\sqrt{d/2}$ and exceeds $(\log M)^2$ for all large $r$.

For each symmetric binary $r$ by $r$ matrix $S$, the vectors $(x,Sx)$ with $x\ne0$ form an independent set. Any subset whose first coordinates span determines $S$. A uniform $m$-subset of nonzero first coordinates fails to span with probability at most $2^{r-m}$ by taking a union bound over hyperplanes. Hence
\begin{equation}\label{sympcount}
             i_m(G)\ge (1-2^{r-m})2^{r(r+1)/2}\binom{2^r-1}{m}.
\end{equation}
Take $C_*\ge1$, so $m\sim4C_*r\log 2$. The binomial factor to the power $1/m$ is at least $(2^r-1)/m\gg_{C_*}\lambda/\log M$, and the factor from the matrices gives an unbounded gain.

For $0<C_*<1$, compare with the size for $C_*=1$ by the monotonicity
in Section~\ref{singlelog}.

For the sparse examples take $q=2^b>2$ and a nondegenerate alternating form on $\FF_q^{2h}$. Use the nonzero vectors and again join if the value is one. The graph is undirected and loopless. We have
\[
        M=q^{2h}-1,\quad d=q^{2h-1},\quad
        A_G^2=dI+q^{2h-2}(J-H),
\]
where $H$ is the block matrix of equality of projective points. Distinct proportional vectors have no common neighbour, and nonproportional ones impose independent equations. Thus $\lambda=\sqrt d$, with equality on vectors summing to zero inside each block.

Compose the form with any binary linear functional on $\FF_q$ taking one to one. This yields a nondegenerate binary alternating form in $2r=2bh$ dimensions, since pairing with a fixed nonzero vector takes all field values. In suitable coordinates the graph is a subgraph of the binary graph above, so \eqref{sympcount} still applies. Take $q\to\infty$ and $h=q^2$. In particular $\lambda=q^{q^2-1/2}>(\log M)^2$ for large $q$.
Then $m\sim C_*qL$ for $L=\log M$, and
\[
 \frac{i_m(G)^{1/m}}{\lambda/L}
 \ \ge\ \frac{1-o(1)}{C_*\sqrt q}
          \exp\left(\frac{(1+o(1))L}{8C_*q\log 2}\right)
            \longrightarrow\infty .
\]
The density vanishes much more slowly than any fixed inverse power of $M$. In particular this does not obstruct the polynomial range in Theorem~\ref{count}.
\end{proof}

\paragraph{Sparser examples.}
Allowing $\lambda\le\sqrt{2d}$, we can make $(d/M)\log M$ diverge arbitrarily slowly. Let $T=2^r$, take $Q=2^a\to\infty$ with $Q=o(r)$, and note that $a+1\le r$ eventually. Fix a surjective binary linear map $(\ell,\pi):\FF_T\to\FF_2\times\FF_2^a$. On
$(\FF_T^2\setminus\{0\})\times\FF_2^a$ join $(x,u)$ and $(y,v)$ if
\[
           \ell(B(x,y))=1,\qquad u+v=\pi(B(x,y)),\qquad
           B(x,y)=x_1 y_2+x_2 y_1 .
\]
Here $M=Q(T^2-1)$ and $d=T^2/2$. On functions constant in the last coordinate we recover the binary graph for $\ell\circ B$. For any other character $u\mapsto(-1)^{\chi(u)}$ the induced matrix on that Fourier mode is the restriction to nonzero vectors of
\[
             \tfrac12(H_{\chi\pi}-H_{\chi\pi+\ell}),
          \qquad H_f(x,y)=(-1)^{f(B(x,y))}.
\]
Both functionals are nonzero by surjectivity, so each full matrix $H_f$ has orthogonal rows of length $T$ by character orthogonality. Restriction to the nonzero vectors cannot increase the norm. Hence
$\lambda=T=\sqrt{2d}$ suffices. The mode constant in the last coordinate
gives $T/2\le\|A_G|_{\mathbf1^\perp}\|\le T$. Thus the exact norm also
exceeds $(\log M)^2$ eventually, and using it in place of $T$ preserves
the divergence below.

Choose dual binary bases of the two copies of $\FF_T$ for the pairing
$(x,y)\mapsto\ell(xy)$. This pairing is nondegenerate, so $\ell\circ B$
has the binary symplectic form used in \eqref{sympcount}. Each matrix
there gives an independent set of $Q(T-1)$ vertices by including every
last coordinate. Each nonzero first projection occurs exactly $Q$ times.
For $1\le m\le Q(T-1)$ the probability that a fixed hyperplane contains
all first projections is
\[
        \binom{Q(2^{r-1}-1)}{m}\bigg/\binom{Q(2^r-1)}{m}
                           \le 2^{-m}
\]
by comparing factors, with zero numerator if necessary. Thus the same
spanning argument applies. Here $L=\log M$ and $m\sim2C_*QL$, so
$m/r\to\infty$ and $m\le Q(T-1)$ eventually. We obtain
\[
   \frac{i_m(G)^{1/m}}{T/L}
   \ \ge\ \frac{1-o(1)}{2C_*}
       \exp\!\left(\frac{(1+o(1))L}{16C_*Q\log 2}\right)\to\infty .
\]
Indeed $L\sim2r\log 2$ and $r/Q$ may tend to infinity as slowly as desired.

\paragraph{Changing both logarithms.}
To see the necessity of a squared logarithm if both logarithms in \eqref{question} are changed together, replace them by $w=w(M)\to\infty$ with $w=o(L^2)$. For each fixed $C_*>0$ in the binary graph use $m'=\max\{m,2r\}$, where $m=\lceil C_*Mw/(d+1)\rceil$. By monotonicity and \eqref{sympcount} the ratio of $i_m^{1/m}$ to $\lambda/w$ is at least a constant times
\[
                     \frac{w}{m'}\exp(\Omega(L^2/m')) .
\]
This diverges both for $m'=2r$ and for $m'=m\ge2r$.

\section{A finite inequality from the least eigenvalue}\label{gaps}

Alon, Balogh, Morris and Samotij~\cite[Theorem~1.3]{ABMS} bounded
$i_m$ in terms of the least eigenvalue. For each $\varepsilon>0$
and $m\ge C(\varepsilon)M/d$ their upper bound is
$\binom{(\mu/(d+\mu)+\varepsilon)M}{m}$ in the notation below.
We replace the additive slack in the binomial parameter with an explicit
sum over all possible split sizes, valid for every $m$.
This form is useful when $\mu/d$ tends to zero.

\begin{proposition}\label{finite}
Let $G$ be a $d$-regular graph on $M$ vertices, $d\ge1$, with least eigenvalue $-\mu$. Set
\[
        \beta=(d+\mu)/M,\qquad q=1-\beta,\qquad
        h=\lceil\mu/\beta\rceil-1 .
\]
For every integer $m\ge0$,
\[
           i_m(G)\le\sum_{j=0}^m
                \binom h{m-j}\binom{M-h}{j}\,q^{\binom j2},
\]
with $0^0=1$.
\end{proposition}
\begin{proof}
The complement has an eigenvalue $\mu-1$ and degree $M-1-d$, so $0<\beta\le1$. We have $0\le h<M$. For a vertex set $S$ let $I_S(x)$ be the independence polynomial of $G[S]$, with coefficients counting independent sets by size. Put
\[
             F_l(x)=\sum_{j=0}^l\binom lj q^{\binom j2}x^j .
\]
We show by induction, coefficient by coefficient, that
\[
              I_S(x)\preceq(1+x)^h F_{(|S|-h)_+}(x).
\]
This is immediate for $|S|\le h$. Write $|S|=h+l$ with $l\ge1$. The average degree in $S$ is at least $\beta |S|-\mu$ by applying the least eigenvalue bound to its centred indicator. Thus a vertex $v$ of maximum induced degree has
\[
       |S\setminus N[v]|\le q|S|+\mu-1\le h+q(l-1),
\]
using $\beta h\ge\mu-\beta$. The left side is integral. As $F_l$ is coefficientwise nondecreasing
in $l$, the second branch below uses index at most
$\lfloor q(l-1)\rfloor$. Multiplication by $(1+x)^h$ preserves
this order. Apply induction to
$I_S=I_{S\setminus\{v\}}+xI_{S\setminus N[v]}$. It remains to note that
\[
             F_l(x)-F_{l-1}(x)=x F_{l-1}(qx)
                          \succeq x F_{\lfloor q(l-1)\rfloor}(x),
\]
where the inequality follows by comparing the factors of the falling factorials. This proves the induction and the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{universal}]
If $m>M$ the count is zero. For $d\le\lambda$ the binomial bound gives
\[
 \frac{i_m^{1/m}}{\lambda/L}\le\frac{eML}{m\lambda}
       \le e(1+1/\lambda)\frac{\log L}{cL}=o(1).
\]
Suppose henceforth that $d>\lambda$ and put
\[
      p=d/M,\quad \rho=1-p,\quad b=-\log\rho,\quad
      R_*=\frac{M\lambda}{d+\lambda},\quad H=\log(d/\lambda).
\]
For the comparison with the earlier bound, put $W=pm$. At the size
in Theorem~\ref{universal}, $W=c(d/(d+1))L^2/\log L+O(1)$ with
$d/(d+1)=1-O(L^{-2})$ since $d>\lambda>L^2$. Thus $W\ge2L$ eventually and
\cite[Theorem~2.1, (4)]{AR} bounds the ratio to $\lambda/L$ by
\[
     \frac{2eL}W
        \left(\frac{eWd}{4\lambda L}\right)^{2L/W}
       \le O(\log L)L^{-1+2/c+o(1)}.
\]
Here $eWd/(4\lambda L)\le M=e^L$ eventually, since $d<M$ and
$\lambda>L^2$. We first prove a more general inequality.
Uniformly for $1\le\lambda<d\le M-1$, $m\le M$ and $pm/L\to\infty$,
\begin{equation}\label{gapbound}
       i_m^{1/m}\le (1+o(1))\frac{eR_*}{m}
                          \exp\!\left(\frac{H^2}{2bm}\right).
\end{equation}

Bound both binomials in Proposition~\ref{finite} by powers divided by factorials. Then $m!i_m/M^m$ is at most $\E q^{\binom X2}$ for $X\sim\operatorname{Bin}(m,1-h/M)$. This expression is nondecreasing in $q$ and also in the real
parameter $h\in[0,M)$. Indeed, using the same uniform random numbers
for the binomial trials, increasing $h$ decreases $X$ weakly while
$j\mapsto q^{\binom j2}$ is nonincreasing. Since $\mu\le\lambda$ we have $h\le R_*$ and $q\le\rho$. Consequently for any $v\ge0$,
\begin{align*}
 \frac{m!i_m}{R_*^m}
 &\le \sum_{j=0}^m\binom mj \exp\left(Hj-b\binom j2\right)\\
 &\le (1+e^{-v})^m
       \exp\left(\frac{(H+v+b/2)^2}{2b}\right),
\end{align*}
by extracting $e^{-vj}$ and maximising the remaining quadratic exponent. Take $v=\log(pm/L)$. We have $H\le L$, $p\le b\le L$ and $0\le v\le L$ for large $M$, since $\lambda\ge1$ and $1\le d\le M-1$. After division by $m$, replacing the quadratic exponent by $H^2/(2b)$
costs $(v/b+1/2)(2H+v+b/2)/(2m)=O((1+v)L/(pm))=o(1)$. Also $\log(1+e^{-v})\le L/(pm)$.
Using $m!\ge(m/e)^m$ proves \eqref{gapbound}.

The trace of $A_G^2$ gives $\lambda^2\ge d(M-d)/(M-1)$, hence $H\le(L+b)/2$. Since $p\le b\le L$ we have $pH^2/(2b)\le pL^2/(8b)+O(L)$. With $W=pm$ and $C_p=p/(8b)$ this yields
\begin{equation}\label{transition}
       \frac{i_m(G)^{1/m}}{\lambda/L}
       \le (1+o(1))\,\frac{eL}{W}\exp(C_p L^2/W).
\end{equation}
For the size in Theorem~\ref{universal}, substituting the estimate for
$W$ above bounds the ratio by
$O(\log L)L^{C_p/c-1}$. Use $C_p\le1/8$ in general and
$C_p\to C_{p_0}$ at limiting density $p_0\in(0,1)$.

For sharpness let $s$ be a fixed prime power. On the nonzero vectors of $\FF_s^{2r}$ join pairs with \emph{nonzero} alternating pairing for a nondegenerate alternating form. Now $p_0=1-1/s$, $M=s^{2r}-1$, $d=p_0s^{2r}$ and $\lambda=p_0s^r$. Indeed $A_G^2=p_0dJ+(1-p_0)dH_0$ with $H_0$ the block matrix of equality of projective points, whose blocks have order $s-1$.
On $\mathbf1^\perp$ the norm of $A_G^2$ is $(1-p_0)d(s-1)=\lambda^2$,
attained on nonzero mean-zero vectors constant on each block.

Every independent set spans a totally isotropic space, which extends to a maximal one of dimension $r$. Let $N_r$ count maximal ones. Each nonzero vector $v$ belongs to $N_{r-1}$ of them by using the nondegenerate space $v^\perp/\langle v\rangle$. Counting incidences gives $N_r(s^r-1)=(s^{2r}-1)N_{r-1}$ and hence $N_r=\prod_{j=1}^r(s^j+1)$. Since $m/r\to\infty$ and $m=o(s^r)$, a uniform $m$-set in any one of them, omitting zero, spans with probability $1-o(1)$ by the hyperplane union bound. Such sets count only once. Consequently
\begin{align*}
 i_m&=(1+o(1))N_r\binom{s^r-1}{m},\\
 i_m^{1/m}&=(1+o(1))\frac{e s^r}{m}
                   \exp\!\left(\frac{L^2}{8m\log s}\right).
\end{align*}
This attains \eqref{gapbound} to a factor $1+o(1)$. Its ratio to $\lambda/L$ is
\[
           (1+o(1))\,\frac ec(\log L)
                                L^{p_0/(8c\log s)-1}.
\]
This diverges also at equality, completing the proof.
\end{proof}

\paragraph{A finer transition.}
For $p$ bounded away from zero and one, take $m$ so that, up to rounding,
\[
          W=\frac{C_p L^2}{\log L-\log\log L+\xi}
\]
with $\xi$ fixed. For $d\le\lambda$ the ratio is at most
$edL/(\lambda W)\le eL/W=o(1)$. For $d>\lambda$, \eqref{transition} bounds the ratio by $(1+o(1))e^{1+\xi}/C_p$. This is attained asymptotically by the symplectic examples for $p_0=1-1/s$, since the same count applies at these sizes. Thus for limiting density $p_0$ the transition for the numerical multiplier $4e^2$ occurs at $\xi=\log(4e C_{p_0})$, with the bound valid for every strictly smaller $\xi$ and violated in these examples for every strictly larger one. Use the actual density $p$ to prescribe $W$.

\begin{corollary}\label{profile}
For a sequence of $(M,d,\lambda)$-graphs with $M\to\infty$,
suppose $d/M\to 1-1/s$ for a fixed prime power $s$,
$\lambda=M^{1/2+o(1)}$ and the positive integers $m$ satisfy
$m/L\to\tau\in(0,\infty)$. The following bound is sharp for every
$\tau$, as witnessed by the symplectic graphs over $\FF_s$.
We use $\log 0=-\infty$.
\[
 \limsup_{M\to\infty}\frac{\log(m!i_m)}{L^2}\le
 \begin{cases}
 \tau-\tfrac12(\log s)\tau^2,&\tau\le1/(2\log s),\\
 \tau/2+1/(8\log s),&\tau\ge1/(2\log s).
 \end{cases}
\]
\end{corollary}
\begin{proof}
Eventually $d>\lambda\ge1$ and $m\le M$. Use the first sum bounding
$m!i_m/R_*^m$ in the preceding proof, which holds for every $m$.
Take the maximum of $Hj-bj^2/2+bj/2$ over $0\le j\le m$.
The term $bj/2=O(L)$ and the logarithm $m\log 2$ of the binomial sum
are both $o(L^2)$. Since $\log R_*$ and $H$ are both $(1/2+o(1))L$
and $b\to\log s$, the desired upper bound is
$\tau/2+\max_{0\le x\le\tau}(x/2-(\log s)x^2/2)$. In fact the upper
bound holds at any limiting density $p_0\in(0,1)$ on replacing
$\log s$ by $-\log(1-p_0)$. The prime power is used for sharpness.

In the symplectic graph over $\FF_s$ choose $j=\min\{m,r\}$ linearly independent mutually orthogonal vectors in order. There are $\prod_{i=0}^{j-1}(s^{2r-i}-s^i)$ choices by subtracting the current span from its orthogonal complement. The correction factor $\prod_{i<j}(1-s^{2i-2r})$ is bounded below by a positive constant. When $m>r$ choose the remaining distinct nonzero vectors in the span, which contributes $(m-r)r\log s+o(1)$ to the logarithm. Since $L\sim 2r\log s$, these counts attain the two branches.
\end{proof}

\section{Estimating the number of low-degree neighbours}\label{signed}

We now prove Theorem~\ref{count}. Keep its notation and put $L_Q=\log Q$.
In particular
\[
         d=M/Q,\qquad \sqrt d\le D\le d,\qquad R=QD .
\]
For $U\ne\varnothing$ put $\nu_y(U)=Qd_U(y)/|U|$. By \eqref{variance},
\begin{equation}\label{deviation}
                  \sum_y(\nu_y(U)-1)^2 \le CR^2/|U|.
\end{equation}
Thus at most $4CR^2/|U|$ vertices have fewer than $|U|/(2Q)$ neighbours in $U$.

Fix $C_1=1+2\sqrt C$ and choose
\[
 0<\delta<\min\{1/1000,\ \eta/(100(a+1))\}.
\]
In this section $S$ is any set of size $u$ with
\begin{equation}\label{range}
                   RQ^{-\delta}\le u\le C_1R .
\end{equation}
Write $M_y=N(y)\cap S$, $\nu_y=Q|M_y|/u$ and $\theta_{yz}=Q|M_y\cap M_z|/u$. These quantities refer to $S$ and are used for analysis. The tests to be encoded will use only sampled vertices of $S$.

\begin{lemma}\label{tail}
For all sufficiently large $Q$, uniformly in $S$ satisfying
\eqref{range}, if $\nu_y\le L_Q^2$ and $Q^{-11\delta}\le w\le\nu_y$, then
\[
                      |\{z:\theta_{yz}\ge w\}|\le 2a\nu_y/w .
\]
Consequently for any fixed $r>1$ with $11\delta r>B$,
$\sum_z\theta_{yz}^r=O_{B,\eta,a,\delta,r}(1)$ whenever $\nu_y\le2$.
\end{lemma}

\begin{proof}
Let $h$ count the vertices $z$ in question. The mean number of neighbours among them of a vertex in $M_y$ is at least $hw/\nu_y$. If $h>2a\nu_y/w$, count ordered $a$-tuples of distinct such neighbours. The falling factorial at any nonnegative integer $v$ dominates $(v-a+1)_+^a$, so Jensen's inequality and the common-neighbour hypothesis give
\[
                 |M_y|(hw/(2\nu_y))^a\le D Q^{-\eta}h^a.
\]
But
\[
 |M_y|(w/(2\nu_y))^a
       =\frac{u}{Q}\frac{w^a}{2^a\nu_y^{a-1}}
       \gg D Q^{-(1+11a)\delta} L_Q^{-2(a-1)}\gg D Q^{-\eta}
\]
with ratio tending to infinity in the last comparison. For the moment bound, entries below $Q^{-11\delta}$ contribute at most $M Q^{-11\delta r}=o(1)$. For $w=2^iQ^{-11\delta}\le\nu_y$ with $i=0,1,\ldots$, the interval
$[w,2w)$ contributes at most $(2w)^r\,2a\nu_y/w$.
These bounds form a geometric sum bounded in terms of $a,r$, since
$\nu_y\le2$. Intervals starting above $\nu_y$ are empty.
\end{proof}

Fix an even integer $r>2(B+1)/\delta$. Let $0<\rho\le1$, $\ell_\rho=\lceil\rho Q\rceil$, and draw $r$ independent batches of $\ell_\rho$ vertices each, uniformly from $S$ with replacement. For batch $j$ let $N_{yj}$ count the draws in $N(y)$, with repetitions. Put
\[
 Z_{yj}=1-QN_{yj}/\ell_\rho,\qquad Y_y=\prod_{j=1}^r Z_{yj},\qquad
 T_x(W)=\sum_{y\in N(x)\cap W}Y_y .
\]
The signed terms have small mean when the degree into $S$ is typical. Writing $g_y=1-\nu_y$ we have
\begin{align}
 \E Y_y&=g_y^r\ge0, \notag\\
 \Cov(Y_y,Y_z)&=(g_yg_z+c_{yz})^r-(g_yg_z)^r,\qquad
 c_{yz}=\frac Q{\ell_\rho}\left(\theta_{yz}-\frac{\nu_y\nu_z}{Q}\right).
 \label{cov}
\end{align}
Indeed the covariance in one batch follows by summing the $\ell_\rho$ single-draw covariances. Take products using batch independence.

\begin{lemma}\label{varlemma}
There is an exceptional set of $o(u)$ vertices depending only on $S$
such that for each $x$ outside it, every $0<\rho\le1$ and every fixed
$W$ on which $\nu_y\le L_Q^2$,
\[
     \Var T_x(W)\ll \rho^{-r}\big(d_W(x)+D^2 Q^{-2\delta}\big).
\]
Both estimates are uniform in $S$ satisfying \eqref{range}, $\rho$ and $W$.
The constants and the threshold for $Q$ may depend on $B,\eta,C,a,\delta,r$.
\end{lemma}
\begin{proof}
Set $P=\{y:|g_y|>Q^{-\delta}\}$. By \eqref{deviation}, $|P|=O(R Q^{3\delta})$. The variance hypothesis \eqref{variance} applied to $P$ shows that at most $O(RQ^{-5\delta})=o(u)$ vertices have $d_P(x)> DQ^{4\delta}$, since the centring term $|P|/Q$ is $O(DQ^{3\delta})$. Fix any other $x$.

For $y,z\notin P$, \eqref{cov} gives
\[
 |\Cov(Y_y,Y_z)|\ll_r \rho^{-r}
                    (Q^{-2\delta r}+\theta_{yz}^r+Q^{-r}).
\]
Here $\nu_y,\nu_z\le2$. By Lemma~\ref{tail} and
$M(Q^{-2\delta r}+Q^{-r})=o(1)$ each row sum of this bound is $O(\rho^{-r})$. Thus the variance from $W\setminus P$ is $O(\rho^{-r}d_W(x))$.

On $P\cap W$, factoring the difference of powers in \eqref{cov} gives
\[
     |\Cov(Y_y,Y_z)|\ll_r\rho^{-r} L_Q^{4r+4}(\theta_{yz}+Q^{-1}).
\]
For each $y$, at most $2aL_Q^2Q^{11\delta}$ entries have $\theta_{yz}\ge Q^{-11\delta}$ by Lemma~\ref{tail}, with no such entry when $\nu_y<Q^{-11\delta}$. Always $\theta_{yz}\le L_Q^2$ here. There are at most $DQ^{4\delta}$ rows in $P\cap W\cap N(x)$.
The large entries therefore contribute $O(DQ^{15\delta}L_Q^4)$ to
the sum of $\theta_{yz}+Q^{-1}$. The remaining entries contribute
$O((DQ^{4\delta})^2 Q^{-11\delta})$. Thus the variance from this part is at most
\[
 O\!\left(\rho^{-r}L_Q^{4r+8}
       (D Q^{15\delta}+D^2 Q^{-3\delta})\right)
      =O(\rho^{-r}D^2 Q^{-2\delta}),
\]
using $D\ge Q^\eta$ and $17\delta<\eta$. Twice the sum of the two variances bounds the total variance.
\end{proof}

\section{Covering most of a sparse set}\label{cover}

Call a nonempty set $S$ sparse if the maximum degree induced on it is at most $\tau |S|/Q$, for a sufficiently small constant $\tau>0$ fixed below. For $u>0$ write
\[
                         b=b(u)=\max\{0,\log(R/u)\}.
\]
The following lemma requires very few samples from $S$ when $u$ is comparable to $R$. Its allowance for smaller $u$ will be paid for in the final count.

\begin{lemma}\label{coverlemma}
For each integer $u$ in $RQ^{-\delta/10}\le u\le C_1 R$, there is a family of at most $\exp(O(QL_Q(b+1)))$ sets, each of size at most $R\exp(O(b+1))$, such that every sparse $S$ of size $u$ meets some member in at least $0.9u$ vertices.
\end{lemma}
\begin{proof}
Choose $0<\varepsilon<10^{-6}$ with $(1-\varepsilon)^r>0.99$, then
$0<\tau<10^{-6}\varepsilon$. Fix an odd integer
$h>100(B+1)/\delta$ for the number of repetitions. Choose $K$ sufficiently
large in terms of these parameters and the constants in Theorem~\ref{count}.
Put
\[
               a_0=K(b+1),\qquad a_*=\log(M/R)-a_0.
\]
If $a_*\le a_0$, use the whole vertex set, since $M\le R e^{2a_0}$. Otherwise $M e^{-a_0}>R e^{a_0}$.

\paragraph{The initial sample.}
Fix $S$ as in the lemma. Let $P_0=K_0(b+1)$, choosing $K_0$ sufficiently large after $K$. Draw $\lceil P_0Q\rceil$ uniform vertices of $S$ with replacement. Take $W_0$ to consist of the vertices whose neighbourhood contains at most $\varepsilon P_0/2$ draws, counted with repetitions. Some choice satisfies
\begin{equation}\label{init}
 \begin{split}
 |W_0|&\le Me^{-a_0},\qquad |S\cap W_0|\ge0.99u,\qquad
              \nu_y\le L_Q^2\quad(y\in W_0),\\
 &\sum_{y\in W_0:\nu_y>\varepsilon}
               \nu_y |1-\nu_y|^r\le10^{-6}u .
 \end{split}
\end{equation}
Indeed a vertex of $S$ is excluded with probability at most $4\tau/\varepsilon$ by Markov's inequality, since $\lceil P_0Q\rceil\le2P_0Q$ and its degree
within $S$ is at most $\tau u/Q$. For $\nu_y>\varepsilon$ the inclusion probability is at most $\exp(-P_0\nu_y/8)$ by the binomial lower tail, since the mean is at least $P_0\nu_y$. This excludes all $\nu_y>L_Q^2$ with probability $1-o(1)$, since $M\le Q^B$. By \eqref{deviation} at most $4CR^2/u=O(R e^b)$ vertices have $\nu_y<1/2$, at most $0.01 M e^{-a_0}$ for large $K$, since $M e^{-a_0}> R e^{a_0}$. Among all others the expected number included is at most $M e^{-P_0/16}$. Finally, for $w>\varepsilon$ and $P_0\ge1$,
\[
 w|1-w|^r e^{-P_0 w/8}
                \le C_r e^{-P_0\varepsilon/16}|1-w|^2,
\]
as the remaining exponential bounds the polynomial factor. Apply \eqref{deviation}. The expected sum in \eqref{init} is $O(u\exp(-P_0\varepsilon/16+2b))$. Taking $K_0$ large after $K$ makes each of the expected losses,
the expected number retained with $\nu_y\ge1/2$, and the expected
weighted sum smaller than one tenth of its respective allowance
$0.01u$, $0.99 M e^{-a_0}$ and $10^{-6}u$. By Markov's inequality, the three failure probabilities together
with the chance of retaining any $y$ with $\nu_y>L_Q^2$ sum to at most
$0.3+o(1)$. This gives a simultaneous choice.

\paragraph{The iteration.}
Set $a_{i+1}=\min\{2a_i,a_*\}$ until $a_*$ is reached. Suppose $W_i\subseteq W_0$ satisfies
\[
             |W_i|\le M e^{-a_i},\qquad |W_i\cap S|\ge0.9u .
\]
Having fixed all earlier choices, put $Z_i=\{y\in W_i:\nu_y\le\varepsilon\}$ and $z_i=|Z_i|\ge0.9u$, using the degree condition inside $S$. Set $\rho=(i+1)^{-2}$ and take $h$ fresh independent copies of the batches defining $T_x(W_i)$ in Section~\ref{signed}. Use the same samples for every $x$. Let $W_{i+1}$ consist of all $x\in W_0$ for which the median of the $h$ values is less than $z_i/(2Q)$. Testing all of $W_0$ anew prevents successive losses in $S$ from accumulating.

For one copy write $\mu_x=\E T_x(W_i)$. By symmetry and \eqref{init},
\[
 \sum_{x\in S}\mu_x=\frac uQ\sum_{y\in W_i}\nu_y |1-\nu_y|^r
               \le\frac uQ(\varepsilon z_i+10^{-6}u).
\]
Thus fewer than $0.001u$ points of $S$ have $\mu_x>z_i/(4Q)$,
since $4(\varepsilon+10^{-6}u/z_i)<0.001$. Conversely,
$\mu_x\ge0.99d_{Z_i}(x)$, using even $r$ for the nonnegative
contributions from $W_i\setminus Z_i$. If $\mu_x<3z_i/(4Q)$
then $d_{Z_i}(x)<0.8z_i/Q$. By \eqref{deviation} at most
$25CR^2/z_i=O(Re^b)$ vertices of the entire graph satisfy this.

Apart from at most
\[
   O\!\left(\frac{D^2 M e^{-a_i}}{d^2e^{-2a_i}}\right)
       = O\!\left(R\frac{D}{d} e^{a_i}\right)= O(R e^{-a_0})
\]
vertices we have $d_{W_i}(x)\le 2d e^{-a_i}$, by \eqref{variance}. The last estimate uses
$a_i\le a_*=\log(d/D)-a_0$. This exceptional count is at most $0.001u$ on increasing $K$. Exclude also the $o(u)$ exceptions in Lemma~\ref{varlemma}. For each other $x$, Chebyshev's inequality, $d\le D^2$ and $z_i\ge0.9 R e^{-b}$ give the following inequalities with a constant $C_2$ depending
only on the parameters in Lemma~\ref{varlemma}.
\begin{align*}
 \Prb\big(|T_x(W_i)-\mu_x|\ge z_i/(4Q)\big)
 &\le C_2 (i+1)^{2r} e^{2b}(e^{-a_i}+Q^{-2\delta})\\
 &\le e^{-a_i/2}+Q^{-\delta}.
\end{align*}
Before termination $a_i=2^iK(b+1)$, so the first term absorbs the prefactor for large $K$. In the second use $b\le\delta L_Q/10$ and $i=O(\log L_Q)$, since $a_*\le\log M\le BL_Q$. The probability for the median to deviate this far at the given vertex is at most
\[
           2^h(e^{-a_i/2}+Q^{-\delta})^{h/2}
                        \le e^{-4a_i}+Q^{-B-1},
\]
by bounding the number of possible sets of at least $h/2$ deviating
copies by $2^h$. The last inequality follows by bounding the sum in
parentheses by twice its larger term, choosing $K$ large and then $Q$
large. Independence is needed only between copies for a fixed vertex.

A point of $S\cap W_0$ satisfying the three good bounds on its mean,
degree into $W_i$ and variance is lost only on a median deviation.
The initial loss is at most $0.01u$, and the three exceptional sets
cost at most $0.002u+o(u)$. Hence $\E|S\setminus W_{i+1}|\le0.02u$.
Similarly, outside the three exceptional sets for the lower bound on
the mean, the degree and the variance, inclusion requires a median
deviation. Thus
\[
 \E|W_{i+1}|
 \le O(Re^b)+O(Re^{-a_0})+o(u)+M(e^{-4a_i}+Q^{-B-1})
 \le 0.1 M e^{-a_{i+1}},
\]
using $M e^{-a_{i+1}}\ge R e^{a_0}$ and $a_{i+1}\le 2a_i$.
Markov's inequality bounds the probability of losing
more than $0.1u$ points of $S$ by $0.2$, and of exceeding the next
size bound by $0.1$. This gives the inductive choice.

\paragraph{Encoding.}
The last set has size at most $R e^{a_0}$. The initial sample and all later batches use $O(Q(b+1))$ draws altogether, since the batch parameters satisfy $\sum_i(i+1)^{-2}<\infty$ and the rounding costs $O(\log L_Q)$ extra draws up to constant factors. Recording the draws and the integers $z_i$ determines the last set without knowledge of $S$, at a cost of $O(QL_Q(b+1))$ bits. Indeed each draw is a vertex label and $0\le z_i\le M$.
Take all possible outputs, discarding those exceeding the size bound. The successful choices show that the resulting family has the required property.
\end{proof}

\section{Counting the records}\label{record}

\begin{proof}[Proof of Theorem~\ref{count}]
Work directly at any integer $\lceil A QL_Q\rceil\le m\le M$.
Larger sizes give zero and this range is nonempty for large $Q$
because $M=Qd\ge Q^{1+\eta}$. The constants limiting the number
of recorded vertices and the number of possible records will be
chosen before $A$.

Given an independent $m$-set $I$, start with residual set $S=V(G)$ and empty record $F$. Stop when $u=|S|<RQ^{-\delta/10}$ or $S$ is sparse. At each other step inspect a maximum-degree vertex in $G[S]$, breaking ties in a fixed order. If it belongs to $I$ put it in $F$ and delete it and all its neighbours from $S$. Otherwise delete just the inspected vertex. In the end $I\setminus F\subseteq S$ and $F$ sends no edges into $S$. The set $F$ determines the entire procedure by replay.

Each recording reduces the residual size by a factor at most $1-\tau/Q$. The size just before the last recording is positive, so $f=|F|\le1+(Q/\tau)\log M\le B_1 QL_Q$ for some fixed $B_1$ independent of $A$. We will require $A>B_1+1$, so $u\ge m-f>0$. We always have $u\le C_1 R$, since if $S$ is sparse every vertex of $S$ has fewer than $u/(2Q)$ neighbours in $S$ and \eqref{deviation} applies.

For fixed $u,f$ we claim that the number of distinct possible records is at most
\begin{equation}\label{records}
                \exp(C_3 QL_Q(b+1))\,\frac{R^f}{f!},
                    \qquad b=\max\{0,\log(R/u)\}.
\end{equation}
For $u<RQ^{-\delta/10}$ use $M^f/f!$.
Indeed, $f\log(M/R)\le BB_1 QL_Q^2$ and $b\ge\delta L_Q/10$, so this
case only requires $C_3\ge10BB_1/\delta$. Otherwise the stopping
rule implies that $S$ is sparse. Assign each record exactly one
member $W$ of the family of Lemma~\ref{coverlemma} for which
$|S\cap W|\ge0.9u$.

Fix $W$ and put $\ell=\lceil4(B+1)QL_Q\rceil$. We count pairs
$(F,\sigma)$ consisting of an assigned record and a word
$\sigma\in W^\ell$. For the record $F$ write $S'=S\cap W$.
Require that all letters be in $S'$ and that the word meet the
neighbourhood of every vertex with at least $|S'|/(2Q)$ neighbours
in $S'$. A uniform word in $(S')^\ell$, sampled with replacement,
misses any one such neighbourhood with probability at most
$e^{-\ell/(2Q)}\le Q^{-2(B+1)}$. Thus each record supplies at least
$(1-Q^{-B-2})(0.9u)^\ell$ words.

Conversely, for a fixed word let $U$ be the vertices with no neighbours
among its letters. This set depends only on the word. If the word
occurs in any counted pair then $F\subseteq U$, while \eqref{deviation}
applied to the corresponding $S'$ gives
\[
           |U|\le 4CR^2/|S'|\le \Gamma R e^b,\qquad
           \Gamma=1+40C/9.
\]
There are at most $(\Gamma R e^b)^f/f!$ possible records for that word.
Dividing the two counts, the number assigned to $W$ is at most
\[
      \frac{1}{1-Q^{-B-2}}\left(\frac{|W|}{0.9u}\right)^\ell
                    \frac{(\Gamma R e^b)^f}{f!}.
\]
Here $u\ge R e^{-b}$ and $|W|\le R\exp(O(b+1))$.
Summing over the family and using $f\le B_1QL_Q$ proves
\eqref{records} with $C_3$ independent of $A$.

Since $C_1>1$ and $u\le C_1R e^{-b}$, multiplying \eqref{records} by $u^{m-f}/(m-f)!$ bounds the number of independent $m$-sets for fixed $u,f$ by
\[
 \frac{R^m}{m!}\binom mf C_1^m
           \exp\big(C_3 QL_Q+(C_3 QL_Q-m+f)b\big).
\]
Choose $A>B_1+C_3+1$ so the coefficient of $b$ is negative.
Summing over $f$ gives a factor at most $2^m$ and summing over
$1\le u\le M$ gives a factor at most $M$. Since
$\log M+C_3 QL_Q\le m$ for large $Q$ and $m!\ge(m/e)^m$,
\eqref{bound} follows with $C_0=2e^2 C_1$.
\end{proof}

\section{Sampling and relabelling}\label{applications}

In this section take $D=\sqrt{M/Q}$ so $R^2=MQ$. We give the two elementary ways to use Theorem~\ref{count}, following Mubayi and Verstra\"ete \cite{MV} and Alon and R\"odl \cite[Lemma~3.1]{AR} respectively. Suppose that $G$ avoids $H$, that $m=\lceil A Q\log Q\rceil$ and that $n\ge m$. We assume $m\le M$, automatic eventually under the counting hypotheses.

Let $0<c<1/C_0$ and $N=\lfloor cmM/R\rfloor$. Since $M/R=D$
and $m/R=o(1)$, eventually $m\le N\le M$. A fixed $m$-set lies in
a uniform $N$-set with probability $(N)_m/(M)_m\le(N/M)^m$, using
falling factorials. Thus the expected number of independent $m$-sets in
the sample is at most
\[
                 (C_0 R/m)^m (c m/R)^m <1.
\]
This gives $r(H,K_n)\gg mD$ by taking the induced subgraph. For two forbidden colours place two independently relabelled copies of $G$ on the same $M$ vertices. The expected number of $m$-sets independent in both is at most
\begin{equation}\label{relabel}
  \frac{i_m(G)^2}{\binom M m}
       \le\left(\frac{C_0^2 R^2}{Mm}\right)^m
       =\left(\frac{C_0^2 Q}{m}\right)^m=o(1).
\end{equation}
Use the first colour on the first copy, the second on the remaining edges of the second copy and the clique colour elsewhere. Thus $r_2(H;K_n)>M$.

\subsection{Polarity graphs and cycles}
We temporarily retain loops and count each loop once in the degree.
The polarity graphs in row $j$ have $M=1+q+\cdots+q^j$ vertices
and degree $d=q+1$. For the last two rows see
\cite[\S3.4]{AR} and \cite{LUW}.
\[
 \begin{array}{c|l|c|c}
 j & q & \text{excluded after loop deletion}&
       \text{nonprincipal spectral bound}\\ \hline
 2&\text{prime power}&C_4&\sqrt q\\
 3&\text{odd power of }2&C_6&\sqrt{2q}\\
 5&\text{odd power of }3&C_{10}&\sqrt{3q}
 \end{array}
\]
For the first row take orthogonality of projective points in three
coordinates for the usual dot product. Distinct points have a unique
common neighbour, giving the matrix square $qI+J$ and excluding $C_4$.
The other rows use polarities of the symplectic generalised quadrangle
$W(q)$ and the split Cayley hexagon $H(q)$, respectively. Their
polarities $\pi$ satisfy $x\in\pi(y)$ if and only if $y\in\pi(x)$.
The incidence graphs have diameter $h=j+1$ and girth $2h$. A cycle of
length $2j$ in the polarity graph would give one of the same length in
the incidence graph by replacing alternate points by their polar lines.
These lines are distinct since the polarity is a bijection.

For these last two rows ($h=4,6$), let $A_*$ be the looped matrix.
Order the lines by polarity
so the incidence graph has adjacency matrix $P$ with zero diagonal
blocks and both off-diagonal blocks equal to $A_*$. Put
$F_0=1$, $F_1=X$ and $F_i=XF_{i-1}-qF_{i-2}$. For $2\le i<h$,
$F_i(P)-F_{i-2}(P)$ is the distance-$i$ matrix. Indeed it counts
non-backtracking walks of length $i$, by removing the $q+1$ reversals
at length two and the $q$ possible reversals of an extended walk
thereafter. Such walks are unique shortest paths by the girth.
Thus $F_{h-1}(P)$ sums the odd distance matrices and has both
off-diagonal blocks equal to $J$. Acting on $(v,v)$ with
$v\perp\mathbf1$ gives $F_{h-1}(A_*)v=0$. The polynomials
$F_3=X(X^2-2q)$ and $F_5=X(X^2-q)(X^2-3q)$ give the stated bounds.

Deleting loops changes the norm by at most one. With $Q=M/d\asymp q^{j-1}$ and $D=\sqrt d$ we get \eqref{variance}. No $j$ vertices have $j$ common neighbours since $K_{j,j}$ contains $C_{2j}$. Thus Theorem~\ref{count} applies with $B=3$, $a=j$, $C=8$ and $\eta=1/16$, since
$q^{j-1}\le Q\le2q^{j-1}$. Choose $q\asymp(n/\log n)^{1/(j-1)}$ small enough that $m\le n$ and $m\asymp n$. This is possible since consecutive allowed values have bounded ratio. The two sampling arguments give the cycle lower bounds in Theorems~\ref{main} and~\ref{single}.

\subsection{Norm graphs with multiplicative cosets}\label{norm}

We use the quotient projective norm graph of Alon, R\'onyai and
Szab\'o~\cite[\S4, before Theorem~9]{ARS}. See also the original norm
graphs of Koll\'ar, R\'onyai and Szab\'o~\cite{KRS}, the spectral
analysis in \cite{Szabo} and the coset construction of Lenz and
Mubayi~\cite[\S4 of the preprint]{LM}. They sketch its extension by
norms for Ramsey lower bounds in \cite[\S5 of the preprint]{LM}.
We give the calculation to track the parameters. Fix $s\ge2$, put $\kappa=s-1$ and let
\[
         h=\left\lfloor ((t-1)/\kappa!)^{1/\kappa}\right\rfloor\ge1 .
\]
For a prime power $q$ with $h\mid q-1$, let $H\le\FF_q^\times$ have order $h$. Write $[u]$ for a coset. Take vertices
\[
                (X,[u])\in\FF_{q^\kappa}\times(\FF_q^\times/H)
\]
and join two when $X+Y\ne0$ and $[N(X+Y)]=[u][v]$ with $N$ the norm to $\FF_q$, using $(Y,[v])$ for the second vertex. Including loops gives a regular matrix $A_*$ of degree $d=q^\kappa-1$ on $M=q^\kappa(q-1)/h$ vertices.

Two different vertices with equal first coordinates have no common neighbour. For $X\ne X'$ the ratio $(Y+X)/(Y+X')$ ranges bijectively over the large field excluding $0,1$ as $Y$ avoids the two zeros. Its norm must belong to $[u/u']$. Each admissible $Y$ determines exactly one last coordinate of a common neighbour. Writing $c=(q^\kappa-1)/(q-1)$, there are $hc-\bfone_{[u]=[u']}$ such neighbours. Hence
\[
                  A_*^2=q^\kappa I+hcJ-hcB_X-B_{[u]},
\]
where the two $B$ matrices are block matrices of equality of the indicated coordinate and are positive semidefinite. The nonconstant spectral norm is at most $q^{\kappa/2}$. With $Q=M/d$ this gives \eqref{variance} for $D=\sqrt d$ after deleting loops. The use of the exact $Q$ in centring the matrix matters for large $s$.

For $s$ distinct vertices we may assume their first coordinates are distinct. A common neighbour gives $\kappa$ norm ratios relative to the last vertex, with $h$ lifts of each ratio to a field element $w_i\ne0$. For any fixed lifts put $z=(Y+X_s)^{-1}$ and $c_i=X_i-X_s$. Then
\[
              \prod_{j=0}^{\kappa-1}(1+c_i^{q^j}z_j)=w_i,
                   \qquad z_j=z^{q^j},\quad 1\le i\le \kappa .
\]

Over $\overline{\FF}_q$, divide equation $i$ by
$\prod_{j=0}^{\kappa-1}c_i^{q^j}\ne0$. This gives a product of factors
$z_j+c_i^{-q^j}$ equal to a nonzero constant. For each $j$ the shifts
are distinct as $i$ varies, by injectivity of Frobenius. Lemma~4 of
\cite{ARS}, applied with the $z_j$ independent, gives at most $\kappa!$
solutions. The coordinate $z_0$ recovers $Y$, which fixes $[v]$.
Thus the number of common neighbours is at most $\kappa!h^\kappa\le t-1$.

In particular $Q\sim q/h$. Since $\kappa!h^\kappa<t\le \kappa!(h+1)^\kappa$, we have
\begin{equation}\label{normscale}
\frac{M}{Q^s}=h^\kappa\frac{(1-q^{-\kappa})^s}{(1-q^{-1})^\kappa}
                         \asymp_s t.
\end{equation}
For fixed $t$ we could take $h=1$ throughout and use monotonicity.
For growing $t$ we need the construction only for $t\le C_5\log n$
with $C_5$ fixed. Given $n^{c_1}\le X\le n^{c_2}$ for fixed
$0<c_1<c_2$, take a prime $q\equiv1\pmod h$ in $[hX,2hX]$.
Indeed $h=O(\log(hX))$, so the Siegel--Walfisz theorem
\cite[Chapter~22]{SW} gives such a prime uniformly for large $n$.
With $Y=hX$ the main term in the prime count has order
$Y/(\varphi(h)\log Y)$, which dominates the error $O(Y/\log^4 Y)$.
We get $X/2\le Q\le2X$, and eventually $M\le Q^{s+1}$,
$D\gg_s Q^{(s-1)/2}$ and $t\le DQ^{-1/4}$. This verifies
Theorem~\ref{count} with tuple length $s$, $B=s+1$, $C=8$ and
$\eta=1/4$.

Choose $X=c_6 n/\log n$ with $c_6>0$ small enough that $m\le n$, $m\asymp n$. Equation \eqref{relabel} proves the biclique lower bound of Theorem~\ref{main}, even for the stated logarithmic range of $t$ with a factor $t$ in \eqref{normscale}. For $s=t=3$ we also have $D\asymp n/\log n$, giving the second assertion of Theorem~\ref{single} by sampling. This finishes the proof of Theorem~\ref{single}. The upper bounds of Theorem~\ref{main} are included below.

\section{Polynomially many forbidden colours}\label{many}

The estimate for sets of size at least $AQ\log Q$ handles boundedly many forbidden colours. For many colours a shorter sample is needed. We give an elementary bound requiring only \eqref{variance}.

\begin{lemma}\label{short}
Suppose that \eqref{variance} holds with $D=\sqrt{M/Q}$,
$M\ge Q^{1+\eta}$ and fixed $\eta,C>0$. There are $c,c_0>0$
depending only on $\eta,C$ such that for $Q\ge Q_0(\eta,C)$
and every integer $2\le l\le c_0 Q\log Q$, a uniform $l$-set is
independent with probability at most $\exp(-c l^2/Q)$.
\end{lemma}
\begin{proof}
Take $c_0=\min\{\eta,1\}$, $l_0=\max\{8,\lceil32/\eta\rceil\}$ and
$c=1/(2l_0^2)<1/100$.
For $2\le l<l_0$ consider just the first pair in a uniform ordering.
The average degree is at least $d-\sqrt{Cd}\ge d/2$ by \eqref{variance}
with $U=V(G)$, where $d=M/Q$. Thus the desired probability is at most
$1-1/(2Q)\le e^{-1/(2Q)}\le e^{-c l^2/Q}$.

For $l\ge l_0$ start with all vertices legal. Repeatedly draw a uniform
legal vertex and remove it and its neighbours from the legal set.
Let $u_i$ be the number legal after $i$ draws, with later sizes zero
if the process stops. The desired probability is
\[
                      \E\prod_{i=0}^{l-1}\frac{u_i}{M-i},
\]
by cancelling the probabilities of each ordered independent tuple.
All factors are at most one. If $u_{\lfloor l/2\rfloor}\le
M\exp(-l/(16Q))$, the remaining factors give a product at most
$\exp(-l^2/(50Q))$. Indeed $l/M=o(1)$ and
$-\log(1-l/M)\le 2l/M=o(l/Q)$ uniformly.

Conditional on any history before such a drop, the probability that a
draw has fewer than $u_i/(2Q)$ neighbours in the legal set is at most
\[
             O(MQ/u_i^2)\le O((Q/M)e^{l/(8Q)})\le Q^{-\eta/2},
\]
by \eqref{deviation}. Every other draw reduces the size by a factor
at most $1-1/(2Q)$. To avoid the drop in the first $\lfloor l/2\rfloor$
steps, fewer than $l/8$ such reductions may occur, so at least $l/4$
draws must be exceptional. The conditional bounds and a union bound over
their indices give probability at most $2^l Q^{-\eta l/8}$.
Writing $x=l^2/Q$, we have uniformly
\[
 \log\frac{2^l Q^{-\eta l/8}}{x e^{-x/50}}
 \le l\log2-\frac{\eta l}{8}\log Q+\log Q+
          \frac{c_0l}{50}\log Q\longrightarrow-\infty .
\]
Here $\eta l\ge32$. Hence the sum of the two contributions is at most
$e^{-x/50}(1+o(x))\le e^{-x/100}$.
\end{proof}

\begin{proof}[Lower bounds in Theorem~\ref{grow}]
First treat the cycles, and the bicliques with $t\le C_5\log n$.
The constant $C_5$ will be fixed by the random construction below,
before choosing $c_7$ and then $k_0$. For any fixed $0<c_7\le1$ use
the preceding graph families at scale
\[
                 n^{1/2}\le X=c_7 kn/\log n\le n^{B_0+1}.
\]
In the cycle case one may take the largest admissible $q$ with
$q^{j-1}\le X$, since consecutive choices have ratio at most nine.
In both cases $b_*X\le Q\le2X$ with $b_*=9^{-4}$.
The order $M$ follows from \eqref{normscale} or
$M\asymp Q^{j/(j-1)}$ for cycles. In particular $M\ge Q^{1+\eta}$
eventually with $\eta=1/5$ for cycles and $\eta=1/2$ for bicliques.
In Lemma~\ref{short} take the minima of $c,c_0$ over these families,
independently of $c_7$.
We have $\log M\le\Lambda\log n$ with $\Lambda$ independent of $c_7$.
Take $c_7$ so small that $c/(2c_7)>\Lambda+1$, then
$k_0\ge 2/(b_*c_0c_7)$. For $k\ge k_0$ we have
$Q\ge b_* X\ge 2n/(c_0\log n)\ge\sqrt n$ for large $n$, whence
$n\le c_0Q\log Q$.

Use $k$ independent uniform relabellings of this graph on the same $M$ vertices. The expected number of $n$-sets independent in all copies is, by Lemma~\ref{short}, at most
\[
               \binom M n \exp(-ckn^2/Q)=o(1)
\]
since $ckn^2/Q\ge cn\log n/(2c_7)$. On overlaps use the first
available colour and put uncovered pairs in the clique colour.
For $2\le k<k_0$ the two-copy lower bounds of
Section~\ref{applications}, including the factor $t$ in \eqref{normscale},
suffice by monotonicity, with a constant depending on $k_0$.

For $C_5\log n\le t\le n^{B_0}$ use $k$ independent random graphs of edge probability $p=C_8\log n/(kn)$ on
\[
                   M=\left\lfloor c_9 t(kn/\log n)^s\right\rfloor
\]
vertices each. Uniformly for $0<c_9\le1$ we have $M\le n^{B_0+s(B_0+1)}$
for large $n$. Choose $C_8$ large in terms of $s,B_0$ so that $\binom M n\exp(-kp\binom n2)=o(1)$, then take $c_9$ small enough that $Mp^s\le t/4$. For any $s$ vertices in any one graph the number of common neighbours is binomial of mean at most $t/4$. The chance of at least $t$ is at most $(e/4)^t$, so summing over at most $kM^s$ choices gives $o(1)$ for large enough $C_5$ depending only on $s,B_0$. This fixes $C_5$ also for the first case, which worked for every fixed $C_5$. Colour as before.
\end{proof}

\begin{proof}[Upper bounds in Theorems~\ref{main} and~\ref{grow}]
We give the argument to track constants as the parameters grow. For $H=K_{s,t}$ take $\gamma=s$ and $T=t$. For $H=C_{2j}$ take $\gamma=j/(j-1)$ and $T=1$. For every $v\ge1$ we have
\[
                \ex(v,H)\le C_{10} v^2 (T/v)^{1/\gamma}
\]
by the K\H{o}v\'ari--S\'os--Tur\'an bound~\cite{KST} or the
even-cycle bound of Bondy and Simonovits~\cite{BS}, with
$C_{10}\ge1$ depending only on $s$ or $j$. Indeed for bicliques,
counting ordered $s$-tuples of neighbours gives
$\sum_x(d(x)-s+1)_+^s\le(t-1)v^s$. By convexity the average degree
is at most $s-1+t^{1/s}v^{1-1/s}$, so $C_{10}=s/2$ suffices.

Suppose no forbidden colour contains its target. For
$M=\lceil KT(kn/\log n)^\gamma\rceil$ put
$p=k(T/M)^{1/\gamma}\le K^{-1/\gamma}\log n/n$.
The union of the $k$ forbidden colours has at most $C_{10}M^2p$ edges.
At least half its vertices have degree at most
$\Delta=\lceil 4C_{10}Mp\rceil$. Restrict to those vertices.
An empty neighbourhood spans no edges. Since $v^{2-1/\gamma}$
increases with $v$, each neighbourhood spans at most
\[
        C_{10}\Delta^2 k(T/\Delta)^{1/\gamma}
            =C_{10}\Delta^2 p(M/\Delta)^{1/\gamma}
            \ll\Delta^2 p^{1-1/\gamma}
\]
edges by the same extremal bound. With $\alpha=1-1/\gamma$ take
$f=c\,p^{-\alpha}$ for a small fixed $0<c\le1$ so that the bound
is at most $\Delta^2/f$. For all $n\ge2$, choosing $K$ sufficiently large
makes $p$ uniformly small. Since $Mp=Tk^\gamma p^{1-\gamma}$,
\[
  4C_{10}Mp\le\Delta\le5C_{10}Mp,\qquad
  f_0\le f\le p^{-2(\gamma-1)}\le\Delta^2,\qquad
  \log f\ge(\alpha/2)\log(1/p).
\]
Here $f_0>1$ is any fixed threshold and
$\Delta\ge4C_{10}p^{1-\gamma}$ can also be made uniformly large. The sparse-neighbourhood
theorem of Alon, Krivelevich and Sudakov~\cite[Theorem~1.1]{AKS}
now gives chromatic number $O(\Delta/\log(1/p))$. If necessary add a
disjoint star with $\Delta$ leaves to make the maximum degree exact,
then restrict the colouring back to our vertices. A largest colour class
therefore has size $\gg p^{-1}\log(1/p)\gg K^{1/\gamma}n$,
since $\log(n/\log n)\ge(\log n)/2$. For large enough $K$ it gives
the required $K_n$ in the last original colour.
\end{proof}

\paragraph{Unrestricted parameters.}
For fixed $s\ge2$ and all $n,k\ge2$, $t>(s-1)!$ we obtain
\[
     t(kn/\log(knt))^s\ll_s r_k(K_{s,t};K_n)
                    \ll_s t(kn/\log n)^s .
\]
The same holds for the three cycles with $s$ replaced in the powers by
$j/(j-1)$ and $t$ set to one on both sides. The upper proof already
covers these parameters. For $k,t\le n^{B_0}$ we have
$\log(knt)\asymp_{B_0}\log n$, recovering Theorem~\ref{grow}.

For the biclique lower bound put $L_*=\log(knt)$. First consider
$t\ge C_5' L_*$. Use
$p=C_8' L_* /(kn)$ and $M=\lfloor c_9't(kn/L_*)^s\rfloor$,
with $C_8'$ large and $0<c_9'\le1/(4(C_8')^s)$. We seek
$r_k\ge M+1$, automatic for $M=0$. If $p\ge1$, then $M\le t/4$,
so use a single forbidden colour. If $M<n$, the clique colour suffices.
Otherwise, for $0<p<1$ the two failure probabilities in the random
construction sum to at most
\[
  \exp\big((s+1)nL_*-C_8'nL_*/4\big)
  +\exp\big((1+s(s+1))L_* - t\log(4/e)\big).
\]
Indeed $\log M\le(s+1)L_*$ and $\binom n2\ge n^2/4$.
Choosing $C_8'$ and then $C_5'$ sufficiently large in terms of $s$
makes the sum less than one.

For $t\le C_5'L_*$ we have $L_*\sim\log(kn)$ as $kn\to\infty$,
since $\log t=O_s(\log L_*)$. For cycles set $t=1$, so $L_*=\log(kn)$.
For fixed $0<c_7\le1$ take $X=c_7kn/L_*$. Eventually
$\sqrt{kn}\le X\le kn$ and $L_*\le2\log(kn)$, so Section~\ref{norm}
applies to bicliques with parameter $kn$ and constant $2C_5'$.
In either family $b_*X\le Q\le2X$ and $\log Q\sim L_*$.
Since $Q\le2kn$ and eventually $M\le Q^{s+1}$ for bicliques and
$M\le Q^3$ for cycles, $\log M\le\Lambda L_*$ with $\Lambda$
independent of $c_7$.

Choose $c_7$ with $c/(2c_7)>\Lambda+1$, then
$k_0\ge2/(b_*c_0c_7)$. For $kn\ge N_0(s,C_5',c_7)$ the scale choices
are valid, $Q\ge Q_0(\eta,C)$ and $\log Q\ge L_*/2$.
For $k\ge k_0$ this gives $n\le c_0Q\log Q$ and
$ckn^2/Q\ge cnL_* /(2c_7)$, so the preceding relabelling argument
works even for bounded $n$. For $2\le k<k_0$ we have $t=O_s(\log n)$
and the two-copy argument applies for $n\ge n_0(s,k_0)$.
The remaining cases have $kn<\max\{N_0,k_0n_0\}$, which also bounds
$t$ since $t\le C_5'\log(knt)$. A smaller lower constant covers
these finitely many triples and the finitely many pairs for cycles.

\section{Remaining questions}
By the monotonicity in Section~\ref{singlelog}, the infimum of
admissible universal coefficients in Theorem~\ref{universal} lies between $1/(16\log 2)$ and $1/8$. Can this interval
be closed? For polynomially small densities, how far can one relax
the common-neighbour hypothesis of Theorem~\ref{count}?
The examples of Section~\ref{neg} leave this question open.
For Theorem~\ref{main} it would be interesting to obtain an exponential
threshold in $s$ for two forbidden colours, as in \cite{CLYY} for
three or more fixed forbidden colours.

\paragraph{Research disclosure.}
AI contributed substantially to finding and checking proofs, the Lean
formalization, the literature review and the writing of this article.


\begin{thebibliography}{99}
\raggedright
\bibitem{ABMS} N.~Alon, J.~Balogh, R.~Morris and W.~Samotij, \href{https://doi.org/10.1007/s11856-013-0067-y}{Counting sum-free sets in abelian groups}, Israel J. Math. \textbf{199} (2014), 309--344.
\bibitem{AKS} N.~Alon, M.~Krivelevich and B.~Sudakov, \href{https://people.math.ethz.ch/~sudakovb/sparse.pdf}{Coloring graphs with sparse neighborhoods}, J. Combin. Theory Ser. B \textbf{77} (1999), 73--82.
\bibitem{AR} N.~Alon and V.~R\"odl, \href{https://www.math.tau.ac.il/~nogaa/PDFS/arodl4.pdf}{Sharp bounds for some multicolor Ramsey numbers}, Combinatorica \textbf{25} (2005), 125--141.
\bibitem{ARS} N.~Alon, L.~R\'onyai and T.~Szab\'o, \href{https://www.tau.ac.il/~nogaa/PDFS/norm7.pdf}{Norm-graphs: variations and applications}, J. Combin. Theory Ser. B \textbf{76} (1999), 280--290.
\bibitem{BK} T.~Bohman and P.~Keevash, \href{https://people.maths.ox.ac.uk/keevash/papers/hfree-process-journal.pdf}{The early evolution of the $H$-free process}, Invent. Math. \textbf{181} (2010), 291--336.
\bibitem{BS} J.~A.~Bondy and M.~Simonovits, \href{https://doi.org/10.1016/0095-8956(74)90052-5}{Cycles of even length in graphs}, J. Combin. Theory Ser. B \textbf{16} (1974), 97--105.
\bibitem{Chen} K.~Chen, On the Ramsey number $r(4,t)$, \arx{2612.25670} (2026).
\bibitem{CLYY} Q.~Chen, H.~Liu, Y.~Yang and K.~Ye, Random algebraic constructions for extremal and Ramsey problems, \arx{2510.07997v3} (2025, revised 2026).
\bibitem{CF} D.~Conlon and A.~Ferber, \href{https://doi.org/10.1016/j.aim.2020.107528}{Lower bounds for multicolor Ramsey numbers}, Adv. Math. \textbf{378} (2021), 107528.
\bibitem{SW} H.~Davenport, \emph{Multiplicative Number Theory}, 3rd ed., revised by H.~L.~Montgomery, Graduate Texts in Mathematics \textbf{74}, Springer, New York, 2000.
\bibitem{Davis} C.~Davis and OpenAI Codex (curators), \href{https://itsdavis.com/solved-conjectures/results/off-diagonal-ramsey-order/}{Off-diagonal Ramsey numbers for fixed clique size}, online research notes (2026). See also \href{https://github.com/1337isnot1337/solved-conjectures/blob/e05d082b09f6abc013db9966f846d1ba26f3bc6b/research/off-diagonal-ramsey-order/pilot.md}{Alternating masks and the last row}, \S1.
\bibitem{KW} D.~J.~Kleitman and K.~J.~Winston, \href{https://doi.org/10.1016/0012-365X(82)90204-7}{On the number of graphs without 4-cycles}, Discrete Math. \textbf{41} (1982), 167--172.
\bibitem{KRS} J.~Koll\'ar, L.~R\'onyai and T.~Szab\'o, \href{https://doi.org/10.1007/BF01261323}{Norm-graphs and bipartite Tur\'an numbers}, Combinatorica \textbf{16} (1996), 399--406.
\bibitem{KST} T.~K\H{o}v\'ari, V.~T.~S\'os and P.~Tur\'an, On a problem of Zarankiewicz, Colloq. Math. \textbf{3} (1954), 50--57.
\bibitem{LUW} F.~Lazebnik, V.~A.~Ustimenko and A.~J.~Woldar, \href{https://doi.org/10.1016/S0012-365X(99)90107-3}{Polarities and $2k$-cycle-free graphs}, Discrete Math. \textbf{197/198} (1999), 503--513.
\bibitem{LM} J.~Lenz and D.~Mubayi, \href{https://doi.org/10.1002/jgt.21771}{Multicolor Ramsey numbers for complete bipartite versus complete graphs}, J. Graph Theory \textbf{77} (2014), no.~1, 19--38. See also \arx{1201.2123v2} (2012, revised 2013).
\bibitem{MV} D.~Mubayi and J.~Verstra\"ete, \href{https://doi.org/10.4171/JEMS/1359}{A note on pseudorandom Ramsey graphs}, J. Eur. Math. Soc. \textbf{26} (2024), 153--161.
\bibitem{Fixed} OpenAI, \href{https://github.com/openai/math/blob/main/preprints/Sharp-Logarithmic-Exponents-for-Fixed-Off-Diagonal-Ramsey-Numbers-September-24-2026/paper.pdf}{Sharp logarithmic exponents for fixed off-diagonal Ramsey numbers}, preprint, 24 September 2026.
\bibitem{Sam} W.~Samotij, \href{https://doi.org/10.1016/j.ejc.2015.02.005}{Counting independent sets in graphs}, European J. Combin. \textbf{48} (2015), 5--18.
\bibitem{Sawin} W.~Sawin, \href{https://doi.org/10.1016/j.jcta.2021.105579}{An improved lower bound for multicolor Ramsey numbers and a problem of Erd\H{o}s}, J. Combin. Theory Ser. A \textbf{188} (2022), 105579.
\bibitem{Shangguan} C.~Shangguan, A tight lower bound for the Ramsey number $r(4,t)$, \arx{2612.25127} (2026).
\bibitem{Szabo} T.~Szab\'o, \href{https://doi.org/10.1016/S0020-0190(02)00482-9}{On the spectrum of projective norm-graphs}, Inform. Process. Lett. \textbf{86} (2003), 71--74.
\bibitem{VS} J.~Verstra\"ete, Recent progress in Ramsey theory, \arx{2503.22094v2} (2025).
\bibitem{V} J.~Verstra\"ete, \href{https://ems.press/content/serial-article-files/53597\#page=70}{Question 16}, in \emph{Combinatorics}, \href{https://doi.org/10.4171/OWR/2026/1}{Oberwolfach Rep. \textbf{23} (2026), no.~1}, pp.~74--75.
\bibitem{Wig} Y.~Wigderson, \href{https://doi.org/10.1090/proc/15447}{An improved lower bound on multicolor Ramsey numbers}, Proc. Amer. Math. Soc. \textbf{149} (2021), 2371--2374.
\bibitem{Yang} Y.~Yang, Single-graph rational exponents in mixed multicolour Ramsey theory, \arx{2610.26061} (2026).

\end{thebibliography}
\end{document}